\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{microtype,xcolor,needspace,fancyhdr}
\definecolor{ink}{HTML}{173C57}
\definecolor{accent}{HTML}{126269}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Initial Algebraic Information, State Dimension and Square-Root Depth in Analytic Iteration},pdfauthor={Etsuo Kato}}
\newcommand{\result}[1]{\par\addvspace{7pt}\Needspace{4\baselineskip}\noindent\textbf{\color{ink}#1}}
\newcommand{\lead}[1]{\par\addvspace{4pt}\Needspace{3\baselineskip}\noindent\textit{#1}}
\title{\color{ink}\LARGE\bfseries Initial Algebraic Information, State Dimension\\[3pt] and Square-Root Depth in Analytic Iteration}
\author{Etsuo Kato}
\date{2 January 2027}
\newcommand{\proofend}{{\unskip\nobreak\hfil\penalty50\hskip1em\null
  \nobreak\hfil\(\square\)\parfillskip=0pt\finalhyphendemerits=0\par}}
\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We determine the minimum degree of a normal extension that absorbs the exceptional quotients in a tower of observation fields. For repeated real square-root computations, the base-two logarithm of the stabilized degree gives a lower bound on the joint gate count. Growth rates of group exponents and Frattini lengths give lower bounds on update depth. Sampling every $k$th observation multiplies both rates by $k$. For scalar square-root formulas the minimum update depth per original step converges to a value between the Frattini-length rate and twice that rate. We show that finite state cannot lower the asymptotic depth of direct scalar evaluation. An explicit degree-four example attains the factor two. For dyadic roots of order $2^s$ along a squaring orbit with a rationally readable parameter, one coordinate suffices exactly when $s\le 2q$ under a common depth bound $q\ge1$ on update and output. Otherwise two suffice. For every nontrivial finite 2-group we construct a one-coordinate system whose optimal update depth equals its Frattini length. This depth is unbounded even with the exponent bound fixed at two. A quadratic inverse branch has depth rate one half and optimal depth $\lceil k/2\rceil$ for $k$ grouped steps.
\end{abstract}
\noindent\textbf{Keywords.} Analytic iteration, square-root depth, normal closures, state dimension, iterated wreath products.

\Needspace{11\baselineskip}
\section{Three resource measures}\label{sec:1}

We use the tail model of \cite{KatoDimension,KatoRadicals}. A nonconstant real analytic germ $T$ fixes $\alpha$, and $x_n\to\alpha$ without reaching it, with $x_{n+1}=T(x_n)$ and $x_n\in\mathbb A=\mathbb R\cap\overline{\mathbb Q}$ eventually. A finite vector of real algebraic numbers is initialized once. A fixed update $R$ and output $h$ with real algebraic constants then produce $x_{n_0+j}=h(R^{\circ j}(s_0))$. We count ambient real coordinates. Algebraic initialization need not be computable from one observation.

Write $X_j=T^{\circ j}(x)$, $K_n=\mathbb A(X_0,\ldots,X_n)$. Assume that $\bigcup_n K_n$ has finite transcendence degree over $\mathbb A$, as is necessary by \cite[Theorem 2.1]{KatoDimension}. Choose $r$ so that $[K_{j+1}:K_j]=d$ for all $j\ge r$. We call this limit degree $d$ the ordinary degree. Set
\[
F=K_r,\quad E_n=K_{r+n},\quad L_n=\operatorname{Nor}_F(E_n),\quad
\Gamma_n=\operatorname{Gal}(L_n/F).
\]
The base $F$ stays fixed in the definition of initial cost.

We study three quantities. The first is the degree of a normal extension of $F$ after which the residual Galois groups lie in a chosen class. The second is the number of square roots in one joint evaluation of $R$ and $h$ at the same state, with shared intermediate results counted once. The third is the largest number of nested square roots along any path of the computation, with rational operations free. We call the last quantity depth. Simultaneous independent roots count as one layer. Only real nonnegative square roots are allowed. We measure the depths $q$ of $R$ and $q_h$ of $h$ separately, both starting from the current state before the update. Formulas are finite straight-line calculations over $\mathbb A$ with all divisions and roots defined along the tail.

The first quantity concerns functions of the current observation window. No identification with the numerical degree of a particular initial state is assumed. The last two concern actual formulas and can depend on how much information is kept between updates.

\lead{Related work.} Borodin, Fagin, Hopcroft and Tompa \cite{Borodin} study how to decrease the nesting depth of square roots. Horng and Huang \cite{Horng} study minimum-depth radical expressions with roots of unity. Here the same formulas run repeatedly, and a state can retain partial computations for later outputs. The obstruction in Section~4 concerns simultaneous rationalization of two quadratic extensions, as studied more generally in \cite{Festi}. Section~5 uses iterated cyclic wreath products, a classical construction in Galois theory \cite{Odoni}. The cyclic path groups in \hyperlink{thm:5.1}{Proposition~5.1} also occur in \cite{KatoGrowth}. We use their element orders to bound the cost of a repeated update. \hyperlink{thm:5.1}{Proposition~5.1} gives an explicit formula for the cyclic case of the cost bounds in \hyperlink{thm:6.1}{Theorem~6.1}. Section~6 combines the realization of finite groups over large fields \cite{Pop,Harbater} with Razmyslov's result on groups of exponent four \cite{Razmyslov} to separate the two depth bounds by an unbounded factor. Section~7 uses elliptic duplication and the associated Lattès map \cite{Milnor} to exhibit a fractional rate. For related work on constant fields in iterated monodromy and on fixed-point proportions for Lattès maps, see Peng \cite{Peng} and Fariña-Asategui and Radi \cite{Farina}, respectively. We compute the finite-level groups needed for the depth bound directly.

Isaacs and Moulton \cite{Isaacs} study repeated radical extensions over real fields and the role of complex conjugation. Sections~3.3 and 8 use conjugation to measure the number of successive layers of real square roots. Section~8 also compares direct evaluation with computations that retain auxiliary state between updates.

\Needspace{11\baselineskip}
\section{Exact cost for a normal extension}\label{sec:2}

Let $\mathcal C$ be an isomorphism-closed class of finite groups containing the trivial group and closed under subgroups, quotients, finite products and extensions. Write $O_{\mathcal C}(G)$ for the largest normal subgroup of $G$ in $\mathcal C$. It exists because the product of two such subgroups is an extension of one by a quotient of the other. Set
\[
b_n=[\Gamma_n:O_{\mathcal C}(\Gamma_n)].
\]

Call a finite Galois extension $D/F$ admissible if $\operatorname{Gal}(DL_n/D)\in\mathcal C$ for every $n$. Work inside one algebraic closure. Define $\beta_{\mathcal C}(F)$ as the least degree of an admissible extension, with infinity allowed.

\result{Theorem 2.1.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:2.1}{}} The fields $D_n=L_n^{O_{\mathcal C}(\Gamma_n)}$ form an increasing sequence and
\[
\beta_{\mathcal C}(F)=\sup_n b_n.
\]
When finite, their eventual value is the unique smallest admissible normal extension under inclusion. The value is finite precisely when some $\operatorname{Gal}(L_{N+1}/L_N)$ belongs to $\mathcal C$.

\lead{Proof.} Since restriction $\Gamma_{n+1}\to\Gamma_n$ is surjective, the image of a normal subgroup is normal. Closure under quotients therefore implies that the largest normal subgroup in the class maps into the corresponding subgroup at the preceding level. Hence $D_n\subset D_{n+1}$. If $D$ is admissible, the restriction image $\operatorname{Gal}(L_n/(D\cap L_n))$ is normal in $\Gamma_n$ and lies in the class. Thus $D_n\subset D$ for every $n$. Conversely a finite normal field containing all $D_n$ has residual groups contained in $O_{\mathcal C}(\Gamma_n)$ and is admissible. Bounded degrees force the increasing sequence to stabilize. For the final equivalence, \cite[Proposition 3.1 and Theorem 3.2]{KatoRadicals} give persistence of membership for the successive kernels. Once a kernel belongs to $\mathcal C$, all later ones do, and closure under extensions makes $L_N$ admissible. Conversely, if the fields stabilize at $D_N$, then $\operatorname{Gal}(L_{N+1}/L_N)$ fixes $D_{N+1}=D_N$ and lies in the class.\proofend

For the class $\mathcal C_2$ of finite 2-groups the odd part of $[L_n:F]$ alone need not give the exact index. For example $S_3$ has trivial normal 2-subgroup and index six, while the odd part is three. This group calculation illustrates the distinction without asserting that any specified persistent quotient occurs for an analytic orbit.

\result{Corollary 2.2.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:2.2}{}} Suppose a real square-root realization is represented in the subsequence field of \cite[Lemma 2.1]{KatoRadicals}. Let $B$ be generated over $F$ by the state at the beginning of the window $X_0,\ldots,X_{r+n}$, $z$ a transcendence basis of $B$ over $F$, and $B^*$ the normal closure of $B/F(z)$. Then
\[
D_n(z)\subseteq B^*,\qquad \beta_{\mathcal C_2}(F)\le[B^*:F(z)].
\]

\lead{Proof.} The conjugate tower argument \cite[Lemma 4.2]{KatoRadicals} puts $\operatorname{Gal}(B^*L_n/B^*)$ in the class of 2-groups. Since $z$ is independent over $L_n$, the group over $F(z)$ identifies with $\Gamma_n$. Apply the containment proof of \hyperlink{thm:2.1}{Theorem~2.1} after this purely transcendental extension and use $[D_n(z):F(z)]=[D_n:F]$.\proofend

The optimal normal extension might have no distinguished real embedding compatible with an update. \hyperlink{thm:2.1}{Theorem~2.1} alone gives no optimal numerical initialization, and allowing a nonnormal extension changes the minimization problem.

\Needspace{11\baselineskip}
\section{Lower bounds for repeated operations}\label{sec:3}

For a positive integer $a$, let $\operatorname{ord}_2(a)$ denote the exponent of two dividing it. The exponent $\exp G$ of a finite group is the least common multiple of its element orders. Put
\[
\lambda_2=\limsup_{n\to\infty}\frac{\operatorname{ord}_2(\exp\Gamma_n)}{n}.
\]

\result{Theorem 3.1.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:3.1}{}} Suppose a finite-dimensional real square-root realization exists. If the joint calculation of update and output uses $w$ square-root gates and the update alone has depth $q$, then
\[
\log_2 d\le w,\qquad \lambda_2\le q.
\]
Neither inequality depends on the finite number of state coordinates.

\lead{Proof.} Use $B,z,B^*$ as above. By the ordered subsequence construction all shifted observations lie in the same field as the computations. The degrees $\delta_n=[BE_n:E_n(z)]$ are between $1$ and $[B:F(z)]$ by base extension. Thus
\[
[BE_n:B]=\frac{\delta_n d^n}{[B:F(z)]}.
\]
Computing both state and observation through time $r+n$ costs at most $(r+n+1)w$ gates. Thus $[BE_n:B]\le2^{(r+n+1)w}$. Taking logarithms and dividing by $n$ proves the first inequality.

For depth, first compute all updates and retain intermediate states for this finite calculation. Then evaluate all required outputs in parallel. If the output depth is $q_h$, the depth is at most $(r+n)q+q_h$. Starting over $B^*$, adjoin all conjugates over $F(z)$ of the radicals at each layer. At each layer the radicands lie in the preceding normal field, and the kernel embeds in a product of groups of order two. The total exponent over $B^*$ divides $2^{(r+n)q+q_h}$ by induction using $\exp G\mid \exp N\cdot\exp(G/N)$ for $N\trianglelefteq G$, since raising any element to $\exp(G/N)$ puts it in $N$. The resulting normal field contains $L_n(z)$, since it contains the observations and is normal over $F(z)$. Hence
\[
\exp\Gamma_n\mid
\exp(\operatorname{Gal}(B^*/F(z)))\,2^{(r+n)q+q_h}.
\]
Divide the 2-adic inequality by $n$ and take the upper limit.\proofend

The distinction between the two counts matters. In the system $t^+=t^2$, $x=\sqrt{1+t}-1$, the update uses no root and $d=2$ (compare \cite[Section~7]{KatoRadicals}). Indeed $t=(1+x)^2-1$, and the zeros of $1+t^{2^j}$ are primitive $2^{j+1}$-st roots of unity. Each level introduces simple zeros where all earlier extensions are unramified, so each new root doubles the degree. Charging only the update for the first inequality would fail.

\Needspace{8\baselineskip}
\subsection{A bound from elementary abelian layers}\label{sec:3.1}

For a finite 2-group $P$, let $\Phi(P)$ be its Frattini subgroup. Each maximal subgroup has index two and contains all squares. Conversely the quotient by the subgroup generated by squares is elementary abelian, and its hyperplanes separate its points. Thus $\Phi(P)$ is precisely the subgroup generated by squares. Let $\ell(P)$ be the least $j$ with $\Phi^j(P)=1$, taking $\Phi^0(P)=P$. This is the shortest length of a series with elementary abelian factors. Indeed each next term of such a series contains the squares of the preceding term. The operation respects inclusions and surjections, so $\ell$ is monotone on subgroups and quotients. On direct products it takes the maximum. For $N\trianglelefteq P$,
\[
\log_2\exp P\le\ell(P)\le\ell(N)+\ell(P/N),
\]
since after $\ell(P/N)$ iterations the remaining subgroup lies in $N$.

\result{Proposition 3.2.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:3.2}{}} Let $P_n$ be a Sylow 2-subgroup of $\Gamma_n$. Both limits
\[
\lambda_2=\lim_{n\to\infty}\frac{\operatorname{ord}_2(\exp\Gamma_n)}n,
\qquad
\mu_2=\lim_{n\to\infty}\frac{\ell(P_n)}n
\]
exist and equal the infima of the corresponding ratios for $n\ge1$. They are independent of the choice of $r$ after stabilization and satisfy $\lambda_2\le\mu_2$. If a finite-dimensional real square-root realization with update depth $q$ exists, then
\[
\mu_2
=\lim_{n\to\infty}\frac{\ell(O_{\mathcal C_2}(\Gamma_n))}{n}\le q.
\]

\lead{Proof.} Substitution $x\mapsto T(x)$ embeds the union of the observation fields into itself because $T$ is nonconstant. Fix an extension $\sigma$ to an algebraic closure of this union and use its iterates. Then $\sigma^n F\subset E_n$ and
$E_{n+m}=E_n\,\sigma^n E_m$.
Over $L_n$, take the compositum of $L_n$ with all $F$-conjugates of $\sigma^n L_m$ (finitely many since its generators are algebraic over $F$). This is normal over $F$ and contains $L_{n+m}$. Each conjugate is Galois over its corresponding conjugate of $\sigma^n F$, a subfield of $L_n$. Thus the group of the compositum over $L_n$ embeds by restriction into a finite product of copies of $\Gamma_m$. In particular $\operatorname{Gal}(L_{n+m}/L_n)$ is a quotient of a subgroup of that product.

For a finite group $G$ with Sylow 2-subgroup $P$, the quantities $\operatorname{ord}_2(\exp G)=\log_2\exp P$ and $\ell(P)$ are monotone under subgroups and quotients, take maxima on products and are subadditive under extensions. Indeed a Sylow subgroup intersects a normal subgroup in a Sylow subgroup and maps onto a Sylow subgroup of the quotient. Applying these facts to restriction onto $\Gamma_n$ gives subadditivity in $n$ for both numerators. Fekete's lemma proves the limit assertions, and the pointwise bound $\log_2\exp P_n\le\ell(P_n)$ gives $\lambda_2\le\mu_2$.

For independence of the starting window, increase $r$ by one and denote the new objects by primes. Then $F'=E_1$ and $L'_n\subseteq L_{n+1}$, so $\Gamma'_n$ is a quotient of a subgroup of $\Gamma_{n+1}$. Conversely the $F$-conjugates of $L'_n$ generate $L_{n+1}$, since their compositum is normal over $F$ and contains $E_{n+1}$. Their base fields lie in $L_1$, so restriction embeds $\operatorname{Gal}(L_{n+1}/L_1)$ into a product of copies of $\Gamma'_n$. For either group function $\theta$ just considered,
\[
\theta(\Gamma'_n)\le \theta(\Gamma_{n+1})\le \theta(\Gamma_1)+\theta(\Gamma'_n).
\]
Division by $n$ and iteration of this comparison prove independence.

In the tower used for \hyperlink{thm:3.1}{Theorem~3.1} let $N_n$ be the image of $\operatorname{Gal}(B^*L_n/B^*)$ in $\Gamma_n$. This is a normal 2-subgroup of index at most $\kappa=[B^*:F(z)]$ by intersection over $F(z)$. The elementary abelian layers give $\ell(N_n)\le(r+n)q+q_h$. As $N_n\subseteq O_{\mathcal C_2}(\Gamma_n)\subseteq P_n$ and $\ell(P_n/N_n)\le\log_2\kappa$, the lengths $\ell(N_n)$, $\ell(O_{\mathcal C_2}(\Gamma_n))$ and $\ell(P_n)$ differ by at most $\log_2\kappa$. Division by $n$ proves the claim.\proofend

\Needspace{8\baselineskip}
\subsection{Sampling an orbit}\label{sec:3.2}

For an orbit with a finite-dimensional real square-root realization, write $q_k$ for the minimum update depth of a realization of $(x_{kn})_{n\ge0}$. Each $k$ may use a different finite-dimensional state and output of unrestricted depth.

\result{Proposition 3.3.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:3.3}{}} Under the finite transcendence degree assumption of Section~1, for every integer $k\ge1$,
\[
\lambda_2(T^{\circ k})=k\lambda_2(T),\qquad
\mu_2(T^{\circ k})=k\mu_2(T).
\]
If the orbit has a finite-dimensional real square-root realization, then $q_k\ge\lceil k\mu_2(T)\rceil$, even with unrestricted output depth.

\lead{Proof.} Put $S=T^{\circ k}$ and use primes for its observation fields and groups. Thus $K'_j=\mathbb A(X_0,X_k,\ldots,X_{kj})$. Its union has finite transcendence degree by inclusion. Choose $r'$ sufficiently large that $r'$ and $r=kr'+k-1$ are beyond stabilization for $S$ and $T$, respectively. This is allowed by \hyperlink{thm:3.2}{Proposition~3.2}. With $F'=K'_{r'}$ and $E'_n=K'_{r'+n}$, grouping indices by their residues modulo $k$ gives the compositum identities
\[
F=\prod_{i=0}^{k-1}\sigma^iF',\qquad
E_{kn}=\prod_{i=0}^{k-1}\sigma^i E'_n.
\]
Here products denote fields generated jointly inside the algebraic closure used in \hyperlink{thm:3.2}{Proposition~3.2}. In particular $F'\subseteq F$ and $E'_n\subseteq E_{kn}$.

Let $\theta$ denote either group function from \hyperlink{thm:3.2}{Proposition~3.2}. The compositum of $F$ and the fields $\sigma^i L'_n$ for $0\le i<k$ is Galois over $F$, since each shifted splitting field is Galois over $\sigma^i F'\subseteq F$. Its group embeds by restriction in a product of copies of $\Gamma'_n$. It contains $E_{kn}$ and hence $L_{kn}$. Thus $\theta(\Gamma_{kn})\le\theta(\Gamma'_n)$.

For the reverse estimate choose a transcendence basis $\mathbf w$ of $F/F'$ and put $J=F'(\mathbf w)$. Since $F$ is finitely generated over $F'$, its normal closure $\widetilde F$ over $J$ is finite. The tuple $\mathbf w$ remains algebraically independent over $L'_n$, so $L'_n(\mathbf w)$ is the normal closure of $E'_n(\mathbf w)$ over $J$ and has group $\Gamma'_n$. It lies in the normal closure of $L_{kn}$ over $J$. The latter contains $\widetilde F$ and is generated by the $J$-conjugates of $L_{kn}$. Each conjugate is Galois over the corresponding conjugate of $F$ inside $\widetilde F$. Restriction over $\widetilde F$ therefore embeds the remaining group in a product of copies of $\Gamma_{kn}$. We obtain
\[
0\le\theta(\Gamma'_n)-\theta(\Gamma_{kn})
\le\theta(\operatorname{Gal}(\widetilde F/J)).
\]
The right side is independent of $n$. Divide by $n$ and use \hyperlink{thm:3.2}{Proposition~3.2}. Composing the original update $k$ times gives a realization of the sampled tail after aligning its initial state. Applying \hyperlink{thm:3.2}{Proposition~3.2} to any such realization gives the depth bound.\proofend

\result{Corollary 3.4.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:3.4}{}} For an orbit with a finite-dimensional real square-root realization, let $\widehat q_k$ be the maximum of the minimum update depths of the $k$ sampled tails $(x_{i+kn})_{n\ge0}$, $0\le i<k$. Different tails may use different finite-dimensional systems. Then
\[
\mu_2(T)\le\inf_{k\ge1}\frac{q_k}{k}
=\liminf_{k\to\infty}\frac{q_k}{k}
\le\limsup_{k\to\infty}\frac{q_k}{k}
\le\lim_{k\to\infty}\frac{\widehat q_k}{k}
=\inf_{k\ge1}\frac{\widehat q_k}{k}.
\]

\lead{Proof.} \hyperlink{thm:3.3}{Proposition~3.3} gives the first inequality. For each fixed $k$, composing an optimal update for the unshifted sample $a$ times gives $q_{ak}\le a q_k$ for all $a\ge1$, after advancing to a suitable starting index. This proves the first equality by taking the lower limit along multiples of $k$ and then the infimum over $k$.

Fix $k$ and store one optimal state for each residue class modulo $k$. At time $t$ the state of class $i$ represents the first index at least $t$ congruent to $i$ modulo $k$. This can be initialized at any sufficiently late $t$ by advancing each system separately. To go from $t$ to $t+m$ each state needs at most $\lceil m/k\rceil$ updates, since the difference of the two indices is a multiple of $k$ bounded above by $m+k-1$. These updates are performed in parallel across classes. The required counts depend only on $t\bmod k$. Store this residue as one of $k$ algebraic constants and use polynomial interpolation on this finite set to select the correct state from the successive iterates and the correct current output. All candidates are defined on the chosen tails, and the selection and residue update use no roots. Starting in any desired class modulo $m$ gives
$\widehat q_m\le\lceil m/k\rceil\widehat q_k$.
Divide by $m$, take the upper limit as $m\to\infty$, and then take the infimum over $k$. This proves the last equality. The other inequalities follow from $q_k\le\widehat q_k$.\proofend

\Needspace{8\baselineskip}
\subsection{Scalar square-root formulas}\label{sec:3.3}

Under the scalar formula hypothesis below, all starting residues have the same minimum update depth. A normal closure may still contain nonreal functions. We bound the cost of using real square roots by examining how conjugation acts on the Frattini factors.

\result{Theorem 3.5.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:3.5}{}} Suppose a single finite real square-root formula over $\mathbb A$ computes $T(x)$ from $x$ on a punctured neighborhood of $\alpha$. Let
\[
\Pi_k=\operatorname{Gal}(\operatorname{Nor}_{K_0}(K_k)/K_0).
\]
Then $\Pi_k$ is a finite 2-group, and for every $k\ge1$,
\[
\lceil k\mu_2(T)\rceil\le q_k=\widehat q_k\le\max\{0,2\ell(\Pi_k)-1\}.
\]
In particular,
\[
\mu_2(T)\le\lim_{k\to\infty}\frac{q_k}{k}
=\inf_{k\ge1}\frac{q_k}{k}
\le 2\mu_2(T).
\]

\lead{Proof.} To realize the sample of residue $i$ from a realization of the unshifted sample, replace its output $h$ by $T^{\circ i}\circ h$, discarding finitely many initial terms if needed. The update is unchanged. Conversely, for $i>0$, postcomposing the shifted output with $T^{\circ(k-i)}$ recovers the unshifted sample one tick later. Since output depth is unrestricted, $\widehat q_k=q_k$. The lower bound is \hyperlink{thm:3.3}{Proposition~3.3}.

\lead{The full tower.} On either side of $\alpha$, the first $k$ iterates are obtained by a finite tower of square roots over $K_0=\mathbb A(x)$. For fixed $k$ the intermediate arguments stay in the domain after shrinking the interval, since $T$ is a nonconstant analytic germ fixing $\alpha$. Nonzero algebraic functions have only finitely many zeros on a sufficiently small interval, as is seen from the nonzero constant term of a minimal polynomial after clearing denominators. Thus each radical can be treated as a one-sided analytic germ, including the identically zero case. The conjugate tower argument of \hyperlink{thm:3.1}{Theorem~3.1} shows that $\Pi_k$ is a 2-group.

Write $L=\operatorname{Nor}_{K_0}(K_k)$ and $\Pi=\Pi_k$. For each side separately, represent $L$ by complex-valued algebraic germs on that side, extending the given real branch of $K_k$. Indeed, take the minimal polynomial of a primitive element of $K_k/K_0$. Away from its poles and discriminant zeros its roots continue analytically along the interval. Their splitting field contains the prescribed branch and is stable under pointwise complex conjugation. Let $\gamma\in \Pi$ be the resulting automorphism, possibly the identity. It fixes $K_k$ pointwise.

\lead{Real layers.} Put $l=\ell(\Pi)$. For $0\le j\le l$ define
\[
U_j=\Phi^j(\Pi),\qquad H_j=U_j\langle \gamma\rangle,\qquad M_j=L^{H_j}.
\]
These products are subgroups since $U_j$ is characteristic in $\Pi$. We have $M_0=K_0$ and $M_l=L^{\langle \gamma\rangle}\supseteq K_k$. Every $M_j$ consists of real-valued germs. For $j<l$ we insert at most one intermediate field between $M_j$ and $M_{j+1}$.

To see this, work in $H_j/U_{j+1}$ and write $V=U_j/U_{j+1}$ additively. Let $\bar \gamma$ be the image of $\gamma$ and $\iota$ its conjugation action on $V$. Then $\iota^2=1$ and $(1+\iota)^2=0$ over $\mathbb F_2$. Put $V^{\flat}=(1+\iota)V$ and let $J_j$ be the inverse image of $V^{\flat}\langle\bar \gamma\rangle$ in $H_j$. The subgroup $V^{\flat}$ is centralized by $\bar \gamma$, so $V^{\flat}\langle\bar \gamma\rangle$ is elementary abelian. Its quotient by $\langle\bar \gamma\rangle$ is therefore elementary abelian. Conjugation by $v\in V$ sends $\bar \gamma$ to $((1+\iota)v)\bar \gamma$, proving normality of $V^{\flat}\langle\bar \gamma\rangle$. The quotient $H_j/J_j$ is generated by the image of $V$ and hence is elementary abelian. Thus
\[
H_j\ \supseteq\ J_j\ \supseteq\ H_{j+1}
\]
has normal inclusions with elementary abelian factors. When $\iota=1$, $J_j=H_{j+1}$, so a single layer suffices. This always holds at $j=0$ because $\Pi/\Phi(\Pi)$ is abelian.

By Galois correspondence the reversed field tower has at most $\max\{0,2l-1\}$ elementary abelian steps. Each is generated by parallel square roots of elements in the preceding field, by taking quadratic subfields corresponding to a basis of the dual group. All selected roots are real germs. Each nonzero root has fixed sign sufficiently near $\alpha$ on the chosen side, so the prescribed root is a fixed sign times a nonnegative square root. Rational recovery of field elements uses denominators that are nonzero after shrinking the interval. This computes $X_k$ from $x$ on that side within the stated depth.

\lead{One update for both sides.} The sign of $T^{\circ k}(x)-\alpha$ is constant on each sufficiently small side by analyticity. Store the side as a bit alongside the current value, and update the bit by the corresponding map of a two-point set, which is affine on that set. Evaluate both side formulas in parallel. In each formula use the actual input on its active side and a fixed real algebraic point in its own interval otherwise. Both input substitution and output selection are affine in the bit for fixed inputs. Thus no undefined operation is evaluated and no additional root is used. The bit can be initialized on any sufficiently late tail. This proves the upper bound.

Finally $\ell(\Pi_k)/k\to\mu_2(T)$. Indeed every observation extension is finite here, so the successive starting-window comparisons in \hyperlink{thm:3.2}{Proposition~3.2} apply from $K_0$ up to the stabilized window. Those comparisons use only finiteness and change the numerators by a bounded amount with a fixed shift of index. The conclusion follows from \hyperlink{thm:3.4}{Corollary~3.4}.\proofend

\lead{Remark.} \hyperlink{thm:8.3}{Theorem~8.3} shows that the asymptotic factor two is sharp. If conjugation acts trivially on every $U_j/U_{j+1}$ on both sides for every $k$, the proof gives $q_k\le\ell(\Pi_k)$ and the limit equals $\mu_2(T)$. This includes the case in which the normal closures consist of real germs on both sides. The limit also equals $\mu_2(T)$ whenever $\mu_2(T)=0$, without the extra hypothesis.

\Needspace{11\baselineskip}
\section{A sharp tradeoff with a readable parameter}\label{sec:4}

Fix $s\ge1$. Put
\[
t_0=1/2,\qquad t_{n+1}=t_n^2,\qquad
x_n=(1-t_n/2)^{1/2^s}.
\]
The inverse parameter is $t=2(1-x^{2^s})$, so the scalar law is analytic of order two at one. In fact $T(x)-1=-2^{s+1}(x-1)^2+O((x-1)^3)$. Its ordinary degree is $2^s$. Indeed at each new level the zeros of $1-t^{2^j}/2$ are simple and have radii distinct from all earlier ones. Earlier radicals are unramified at such a zero, and the new equation is Eisenstein. The minimum semialgebraic dimension is one by \cite[Theorem 2.1]{KatoDimension}, also clear from the scalar semialgebraic law and the nonconstant tail. With $r=0$, all normal closures lie in fields obtained by adjoining the $2^s$-th roots of unity and the indicated radicals to $F$. Over the enlarged constant field the groups embed in products of cyclic groups of order $2^s$. The constant extension has degree at most two, so $\ell(P_n)\le s+1$ and $\lambda_2=\mu_2=0$. Consistently, storing $t$ alone gives update depth zero and output depth $s$.

We impose a specific observation requirement. The parameter $t_n$ must be a fixed rational function over $\mathbb A$ of the current state. Let $\operatorname{dim}_s(q)$ be the minimum number of real coordinates with this requirement and with both update and observation of depth at most $q\ge1$, where $q$ is an integer. Gates in different coordinates can be evaluated simultaneously.

\result{Theorem 4.1.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:4.1}{}} We have
\[
\operatorname{dim}_s(q)=
\begin{cases}
1 & s\le 2q,\\
2 & s>2q.
\end{cases}
\]
In both cases a joint computation using exactly $s$ square roots per tick suffices and is optimal.

\lead{Proof of the upper bound.} If $s\le q$ store $t$. For $q<s\le2q$ store $v=(1-t/2)^{1/2^{s-q}}$. Recover $t=2(1-v^{2^{s-q}})$ rationally, update $v$ using $s-q$ roots, and compute the output from $v$ using $q$ roots. These computations share the old state.

For arbitrary $s>q$, let $l=\lceil s/q\rceil$ and form a list of algebraic functions of $t$,
\[
v_i(t)=(1-t^{2^i}/2)^{1/2^{s-(i+1)q}},\qquad 0\le i\le l-2.
\]
The output takes $q$ square roots of $v_0$. For $0\le i<l-2$ the new $v_i$ takes $q$ square roots of the old $v_{i+1}$. The last entry is computed from $t$ by $s-(l-1)q$ roots. All operations are parallel across entries. Including output, the total is $s$.

The list need not occupy $l-1$ separate coordinates. Over $\mathbb A(t)$ its entries generate a finite separable extension. Set $z=\sum_{i=0}^{l-2}v_i$. Two embeddings over $\mathbb A(t)$ taking the same value on $z$ give a relation $\sum_i(\zeta_i-\eta_i)v_i=0$ with roots of unity $\zeta_i,\eta_i$. At a zero of $1-t^{2^i}/2$, a small loop multiplies $v_i$ by a nontrivial root of unity and fixes every other entry, since the zero sets have distinct radii. Continuing the relation around this loop and subtracting gives $\zeta_i=\eta_i$. Thus the embeddings coincide and $z$ is primitive. Each entry is a rational function of $(t,z)$. Use these formulas to recover the old entries, compute the new entries in parallel and sum the new entries. All denominators are nonzero germs, hence nonzero sufficiently late. This gives two coordinates with algebraic initialization. Optimality of the count follows from \hyperlink{thm:3.1}{Theorem~3.1}.\proofend

\lead{Example ($s=3$, $q=1$).} Put $\tau=1-t^2/2$, $v_0=(1-t/2)^{1/4}$, $v_1=\sqrt{\tau}$ and $z=v_0+v_1$. Expanding $(z-v_1)^4=1-t/2$ and using $v_1^2=\tau$ gives
\[
v_1=\frac{z^4+6z^2\tau+\tau^2-(1-t/2)}{4z(z^2+\tau)},
\qquad v_0=z-v_1.
\]
The denominator is positive on the orbit. The three roots in
\[
t^+=t^2,\qquad z^+=\sqrt{v_1}+\sqrt{1-t^4/2},\qquad x=\sqrt{v_0}
\]
are evaluated in parallel.

\result{Lemma 4.2.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:4.2}{}} Suppose a field $\Omega_0$ of characteristic zero contains all roots of unity and $y^{2^s}\in \Omega_0$ with $y\ne0$. If $y$ can be computed from $\Omega_0$ in $k$ layers of square roots, then $y^{2^k}\in \Omega_0$.

\lead{Proof.} The normal closure of the calculation has exponent dividing $2^k$ by the layer argument of \hyperlink{thm:3.1}{Theorem~3.1}. Each automorphism sends $y$ to a root of unity times $y$ and fixes the multiplier. Hence the multiplier has order dividing $2^k$. Every automorphism therefore fixes $y^{2^k}$, so $y^{2^k}\in \Omega_0$.\proofend

\lead{Proof of the lower bound in \hyperlink{thm:4.1}{Theorem~4.1}.} Suppose $s>2q$ and one coordinate $u$ suffices. Along a subsequence as in \cite[Lemma 2.1]{KatoRadicals} the parameter $t$ is transcendental because it assumes infinitely many distinct values. By readability $t\in\mathbb A(u)$, so $u$ is transcendental. Enlarge the base to $\Omega_0=\overline{\mathbb Q}(u)$. Both $x_n$ and $x_{n+1}$, interpreted as elements of the subsequence field with $i$ adjoined, are obtained in at most $2q$ layers. \hyperlink{thm:4.2}{Lemma~4.2} gives in $\Omega_0$ elements $a,b$ with
\[
a^2=1-t/2,\qquad b^2=1-t^2/2.
\]
Indeed raise each output to $2^{s-1}$. Eliminating $t$ yields
\[
b^2=1-2(1-a^2)^2.
\]
The quartic has four distinct roots since $a^2=1\pm1/\sqrt2$ at a zero. Its pole at infinity has even order four and gives no ramification over $\overline{\mathbb Q}$. The smooth projective model of this curve has genus one by the double-cover formula with four branch points. Since $a$ is nonconstant, rational functions $a(u),b(u)$ would define a nonconstant map from the projective line to this curve. Riemann--Hurwitz \cite{Stacks} rules it out.\proofend

For $s=3$, one coordinate suffices at depth two and under readability two are necessary and sufficient at depth one. The lower bound uses readability only when placing both radicands in $\overline{\mathbb Q}(u)$. Without this requirement the argument does not determine the minimum.

\Needspace{11\baselineskip}
\section{Depth that no finite state can remove}\label{sec:5}

\Needspace{8\baselineskip}
\subsection{Cyclic local groups}\label{sec:5.1}

\result{Proposition 5.1.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:5.1}{}} For every $s\ge1$ there is a one-coordinate square-root system with $d=2^s$ whose update requires depth at least $s$ in every finite-dimensional square-root realization, regardless of output depth.

\lead{Proof.} Set $d=2^s$, $f(y)=1-(1-y)^d$, and $T(x)=1-(1-cx^2)^{1/d}$ with a positive integer $c$ chosen below. Then
\[
f(T(x))=cx^2,\qquad T(x)=(c/d)x^2+O(x^4).
\]
For sufficiently small $x_0\in\mathbb A$ with $x_0>0$, the orbit decreases to zero through positive algebraic numbers. Storing $x$ and using the identity output gives update depth $s$ and joint count $s$. The following path calculation specializes the large-parameter wreath product construction of \cite{KatoGrowth} to this cyclic case. We include it to specify the parameter range and then compute an element order for the depth bound.

\lead{The path group.} Work over $\mathbb C(x)$. Choose
\[
U=\{y:|y|<\rho\},\qquad 0<\rho<\sin(\pi/d),\qquad c>2^d/\rho^2.
\]
On $\overline U$ we have $|\arg(1-y)|<\pi/d$, so $f$ is injective, vanishes only at zero and never takes the value $1$. Also $|f(y)|\le 2^d$. Call $Y$ a predecessor of $y$ if $cY^2=f(y)$. Set $\Sigma_0=\{\pm1/\sqrt c\}$ and let $\Sigma_{j+1}$ consist of all predecessors of points of $\Sigma_j$. These sets lie in $U\setminus\{0\}$ by induction. Every path ending in $\Sigma_0$ stays in $U$ by the predecessor bound. Each vertex has at most one child there, and points of $\Sigma_0$ have none. Thus the levels are disjoint and the path from a point of $\Sigma_n$ to $\Sigma_0$ is unique. Its transition derivatives $2cY/f'(y)$ are nonzero.

The field generated by all paths through level $n$ is unramified at $\Sigma_n$, since its finite branch points are confined to earlier levels by the radical equations and integrality. At a point of $\Sigma_n$ just one terminal vertex $Y$ has a simple zero of $1-cY^2$. The other radicands are units. A loop gives a full $d$-cycle supported at that vertex. Starting with a single path at level zero, assume inductively that the preceding group is transitive on paths, so conjugation supplies independent cycles at every vertex. Label the children of each vertex by multiplying one chosen radical by the $d$-th roots of unity. Since these constants are fixed, every group element acts by translations between the labeled fibers. Thus the group lies in the cyclic wreath product, and the cycles just obtained generate its entire bottom kernel. Starting at the root gives the full iterated regular cyclic wreath group, and every path has degree $d^n$. A path has degree at most $d^n$ over $\mathbb A(x)$ by its equations, so equality persists there and $r=0$ works. Transitivity identifies the field of all paths with the compositum $\mathbb C(x)L_n$, since all paths are conjugates of the chosen path.

\lead{Element orders.} The geometric group at depth $n$ has an element of order $d^n$. Inductively combine a root cycle with a depth-$(n-1)$ element of order $d^{n-1}$ in one subtree and identities elsewhere. Its $d$th power acts by that element in every subtree. Since the geometric group embeds into the arithmetic group $\Gamma_n$ by restriction, $\lambda_2\ge s$. \hyperlink{thm:3.1}{Theorem~3.1} and \hyperlink{thm:3.2}{Proposition~3.2} now give $s\le\lambda_2\le\mu_2\le s$ for the displayed realization. The same invariants bound every realization from below.\proofend

In Section~4 independent future radicands can be prepared in parallel. Here the nested path action forces the full depth at every scale despite the identical ordinary degree. Both examples have optimal joint gate count $s$, since $\log_2 d=s$ and both constructions attain this bound.

\Needspace{8\baselineskip}
\subsection{Strict separation of the two depth bounds}\label{sec:5.2}

\result{Proposition 5.2.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:5.2}{}} There is a real analytic germ of ordinary degree eight with
\[
\lambda_2=2<3=\mu_2.
\]
It admits a one-coordinate realization with update depth three and joint count three. Both the update depth and the joint count are minimal among all finite-dimensional real square-root realizations.

\lead{Proof.} For a sufficiently large positive integer $c$, put
\[
u=\sqrt{\frac{81+128cx^2}{64(1+cx^2)}},
\qquad T(x)=2-\sqrt{1+\sqrt{\frac{u}{u-1}}}.
\]
At zero, $u=9/8$ and the two remaining roots are $3$ and $2$. Thus the displayed real branches are analytic there. Define
\[
\psi(y)=\frac{(y^2-1)^4}{y^4(y^2-2)^2},
\qquad \varphi(Y)=\frac{81/64-\psi(2-Y)}{\psi(2-Y)-2}.
\]
Substitution gives $\varphi(T(x))=cx^2$, with $\varphi(0)=0$ and $\varphi'(0)=54/47$. Hence $T(x)=(47c/54)x^2+O(x^4)$. A sufficiently small positive algebraic initial point gives a positive algebraic orbit decreasing to zero. Store the current point and use the identity output.

\lead{The one-step group.} Write $M$ for the geometric monodromy group of $\psi$, also that of $\varphi$ up to relabeling. Over $0$ the two points $\pm1$ have multiplicity four. Over infinity the multiplicities at $0,\sqrt2,-\sqrt2$ are $4,2,2$. Since
\[
\psi(y)-1=\frac{2y^4-4y^2+1}{y^4(y^2-2)^2},
\]
the fiber over $1$ consists of infinity with multiplicity four and four simple points. These contributions exhaust $6+5+3=14$ by Riemann--Hurwitz \cite{Stacks}. The branch values of $\varphi$ are therefore
$V=\{-81/128,-17/64,-1\}$, and $\varphi(\infty)=-17/64$.

We determine the needed group properties directly from the three successive quadratic choices in the inverse of $\psi$ at a generic value $t$,
\[
u^2=t,\qquad v^2=u/(u-1),\qquad y^2=1+v.
\]
They give a binary tree of height three. The two halves correspond to $u$, the four pairs to $(u,v)$. In particular $M$ is a 2-group and $\ell(M)\le3$ by the three elementary abelian layers. Take branch loops about $0,1$ generating the fundamental group of the thrice punctured sphere, with permutations $\sigma_0,\sigma_1$. The first swaps the halves. The second is a single four-cycle supported on one half, since it fixes the first choice and moves exactly four leaves in a cycle.

Consider three additive characters to $\mathbb F_2$ given by the signs on the two halves, the four pairs and the eight leaves, respectively, with odd sign coded by one. For $\sigma_0$ these values are $(1,1,0)$. Indeed near $t=0$, $u$ has order $1/2$ and $v$ has order $1/4$, so the four pairs form a four-cycle. For $\sigma_1$ the values are $(0,1,1)$ because its four-cycle interchanges the two pairs in its half. Thus the sum of the three characters vanishes on $M$. An eight-cycle would act transitively at every level and give $(1,1,1)$, since the induced cycles have lengths two, four and eight and hence are all odd permutations. This contradicts the character relation. Since all element orders are powers of two, $\exp M=4$.

Set $\omega=\sigma_0\sigma_1\sigma_0^{-1}\sigma_1^{-1}\in\Phi(M)$. The two factors $\sigma_0\sigma_1\sigma_0^{-1}$ and $\sigma_1^{-1}$ are four-cycles on opposite halves. Consequently $\omega$ interchanges the pairs within each half, and $\zeta=\omega^2\in\Phi^2(M)$ interchanges the leaves in every pair. This proves $\ell(M)=3$.

\lead{Iteration of the rational correspondence.} We prove that the path group over $\mathbb C(x)$ for $\varphi(Y)=cX^2$ is the full iterated wreath product of $M$. The polynomial construction of \cite{KatoGrowth} does not directly cover this rational function. Choose a disk $U$ of radius $\rho$ about zero on whose closure $\varphi$ is holomorphic and injective, with $\varphi(\overline U)\cap V=\varnothing$. Require
\[
c\rho^2>\max\left\{\max_{\overline U}|\varphi|,\ \max_{w\in V}|w|\right\}.
\]
Put $\Sigma_0=\{X:cX^2\in V\}$ and
$\Sigma_{j+1}=\{X:cX^2=\varphi(y)\text{ for some }y\in\Sigma_j\}$.
All these points are nonzero and lie in $U$. As in \hyperlink{thm:5.1}{Proposition~5.1}, every path reaching $\Sigma_0$ stays in $U$ up to that time, has nonzero transition derivatives and is unique from its starting point. No child of a point of $\Sigma_0$ lies in $U$, so the levels are disjoint.

At a point in $\Sigma_n$ all paths through level $n$ continue locally without branching. Indeed an earlier encounter with a branch value would place the starting point in a lower level. No earlier child can be infinite either, since $\varphi(\infty)\in V$. This last observation is essential for a rational map. Exactly one terminal path reaches $\Sigma_0$, and $cY^2$ at its endpoint crosses the corresponding branch value with local degree one. A small loop therefore acts only on the children of that path and realizes the corresponding branch permutation up to conjugacy. Every $w\in V$ occurs, by taking predecessors successively.

Identify each generic child fiber with a reference fiber by transport along a chosen path in the sphere minus $V$. Continuation between two fibers then acts in $M$ after these identifications, by closing the transport to a loop. This gives the wreath product upper bound and ensures that the conjugacies just used are inside $M$. Starting at level zero, suppose the group through level $n$ is transitive on terminal paths. Its action lifts to level $n+1$ by surjectivity of restriction of Galois automorphisms. Conjugation moves each supported permutation to any chosen terminal path. There we obtain conjugates of both $\sigma_0$ and $\sigma_1$, possibly by different elements of $M$. Their images generate $M/\Phi(M)$, so they generate $M$ since every proper subgroup lies in a maximal subgroup. Thus the kernel is the full product of independent copies of $M$. This proves the induction, including transitivity since the cover defining $M$ is connected.

Write $W_0=1$ and $W_{n+1}=W_n^8\rtimes M$ for these groups, with $M$ permuting the factors. The bottom-kernel description and this recursion describe the same tree action. Cutting below the root leaves eight independent subtrees, with the root group permuting them. Transitivity gives path degree $8^n$, also over $\mathbb A(x)$ by the upper bound from the equations. Hence $r=0$ and the geometric splitting field is $\mathbb C(x)L_n$. The geometric group has index at most two in $\Gamma_n$. Indeed $\mathbb A(i)=\overline{\mathbb Q}$, and extending algebraically closed constants from $\overline{\mathbb Q}$ to $\mathbb C$ preserves the degree of the splitting field over the rational function field. To see this, clear denominators in a primitive element's minimal polynomial and take its primitive part. The resulting irreducible bivariate polynomial over an algebraically closed field stays irreducible on extending constants, since a factorization of prescribed degrees would already exist over the original field by the Nullstellensatz. Thus $W_n$ identifies with the restriction image over $\mathbb A(i)(x)$.

\lead{Growth under wreath products.} For any finite 2-group $H$ set $W=H^8\rtimes M$. Then
\[
\exp W=4\exp H,\qquad \ell(W)=3+\ell(H).
\]
The upper bounds follow by extension. For the exponent place an element of order $\exp H$ at one position of the four-cycle $\sigma_1$, with identities elsewhere, and combine this base element with $\sigma_1$. Its fourth power has order $\exp H$.

For the length, $\Phi^3(W)\subseteq H^8$. Work modulo $\Phi(H)^8$ and start with any class in $H/\Phi(H)$ at a single leaf. Take successive commutators with the elements $\sigma_0,\omega,\zeta$ of the canonical copy of $M$, using $mhm^{-1}h^{-1}$ at each step. The results lie successively in $\Phi(W),\Phi^2(W),\Phi^3(W)$, because at each step both inputs belong to the preceding subgroup. In the elementary abelian base quotient a commutator adds a vector to its translate. The first step puts the class at one leaf of each half, the second at one leaf of each pair, and the third at every leaf. Number the leaves so that the starting leaf is the first coordinate. Hence the first coordinate projection of $\Phi^3(W)$ surjects modulo $\Phi(H)$ and therefore onto $H$. Since $W$ maps onto $M$, we have $\ell(W)\ge3$, so $\ell(W)=3+\ell(\Phi^3(W))\ge3+\ell(H)$, including when $H=1$.

It follows that $\exp W_n=4^n$ and $\ell(W_n)=3n$. The possible index two changes each numerator in \hyperlink{thm:3.2}{Proposition~3.2} by at most one. Thus $\lambda_2=2$ and $\mu_2=3$. \hyperlink{thm:3.2}{Proposition~3.2} forces update depth at least three, and \hyperlink{thm:3.1}{Theorem~3.1} forces joint count at least $\log_2 8=3$. The displayed formula attains both.\proofend

\result{Corollary 5.3.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:5.3}{}} For every integer $k\ge1$ there is a one-coordinate example of degree $8^k$ with $\lambda_2=2k$ and $\mu_2=3k$. Its minimum update depth and minimum joint count are both $3k$. In particular the additive gap is unbounded.

\lead{Proof.} Use $T^{\circ k}$ from \hyperlink{thm:5.2}{Proposition~5.2}. We first show that distinct paths of any fixed positive length $m$ have distinct terminal values as algebraic functions. Siblings are distinct because their generic fiber is unramified. If two paths have different parents, the full bottom kernel contains an element moving the first endpoint to a sibling while fixing the second endpoint. Equality of the two values would contradict this action. Thus the terminal value alone has $8^m$ conjugates over $\mathbb C(x)$ and generates the whole path field over $\mathbb A(x)$ by equality of degrees.

For the degree calculation, take $m=kn$. This shows that $\mathbb A(X_0,X_{kn})=K_{kn}$. Consequently $\mathbb A(X_0,X_k,\ldots,X_{kn})=K_{kn}$ for every $n$. Successive degrees are therefore $8^k$ from the start, so $r=0$. \hyperlink{thm:3.3}{Proposition~3.3} gives the two rates for the grouped update. Composing the displayed update $k$ times attains both lower bounds.\proofend

\Needspace{11\baselineskip}
\section{Realizing the two bounds for any finite 2-group}\label{sec:6}

The example in Section~5.2 has a small explicit formula. We now allow the one-step degree to grow and prescribe a regular permutation group. The resulting construction is existential. In particular it places no uniform bound on the number of rational operations.

\result{Theorem 6.1.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:6.1}{}} Let $M$ be a nontrivial finite 2-group. There is a one-coordinate real square-root system with
\[
d=|M|,\qquad \lambda_2=\log_2(\exp M),\qquad \mu_2=\ell(M).
\]
The same system attains minimum update depth $\ell(M)$ and minimum joint count $\log_2|M|$ among all finite-dimensional real square-root realizations of its orbit, with no restriction on output depth.

\lead{Proof.} We construct a split cover, choose a scalar observation on it and then show that iteration retains the full regular wreath products.

\lead{A split fiber.} The field $\mathbb A$ is real closed and large. Indeed, a smooth curve over $\mathbb A$ with a rational smooth point admits a local étale coordinate there. Over $\mathbb R$ its image contains an interval by the inverse function theorem. Infinitely many real algebraic values in that interval lift to algebraic points since the coordinate is quasi-finite on a suitable open neighborhood. By Pop's theorem \cite{Pop}, in the split-fiber form of \cite[Corollary 4.3.2, p. 386]{Harbater}, there is a regular Galois extension of $\mathbb A(v)$ with group $M$ and a completely split unramified rational fiber. Take its smooth projective curve $C$ and write $\pi:C\to\mathbb P^1$ for the cover. By a change of coordinate over $\mathbb A$, put the split fiber over zero and another unramified value at infinity. The geometric branch set $V$ is finite and avoids both. Regularity makes the complex cover connected, with the same group acting regularly on a generic fiber. Since the complex projective line is simply connected and $|M|>1$, this connected cover must branch, so $V\ne\varnothing$. Fix $p_0\in\pi^{-1}(0)$.

\lead{A separating function.} We need a function $G\in\mathbb A(C)$ whose zeros are simple, include $p_0$, and have distinct images under $\pi$, all outside $V\cup\{\infty\}$. Here and below the zero conditions concern geometric points. Choose a second rational point $Q$ over zero, possible since the split fiber has $|M|\ge2$ points. Let $g_C$ be the genus of $C$. For $N\ge 2g_C+3$, consider functions with poles bounded by $NQ$ and vanishing at $p_0$. Riemann--Roch gives independent conditions for any subscheme of length at most three on sections of $\mathcal O_C(NQ)$, since subtracting that subscheme leaves degree greater than $2g_C-2$.

Require a pole of exact order $N$ at $Q$, a simple zero at $p_0$, and no other zero above $0$, $V$ or infinity. These exclude only finitely many proper linear subspaces. Away from these fibers, a double zero at a specified point imposes two further conditions, as do zeros at two distinct specified points of a common fiber. In each case the choices of points form a family of dimension at most one, the latter because $\pi$ is finite. Thus each bad incidence has dimension strictly less than the parameter space, even after taking the closure of its image. The remaining open set has an $\mathbb A$-point by infinitude of the field. This gives $G$. No nonidentity deck transformation preserves $G$, since it moves $p_0$ to a different point above zero where $G$ does not vanish. Hence $\mathbb A(C)=\mathbb A(v,G)$, and the same primitivity holds over~$\mathbb C$.

\lead{The update.} Let $p(v)$ be the real analytic inverse branch at $p_0$ and put $\eta(v)=G(p(v))$. Both $G$ and $\pi$ are local coordinates there, so changing the sign of $G$ if necessary gives $\eta'(0)>0$. For a large positive integer $c$ take
\[
T(x)=\eta(cx^2)=c\eta'(0)x^2+O(x^4).
\]
Starting at a sufficiently small positive algebraic point gives a strictly decreasing positive algebraic orbit converging to zero. Algebraicity follows from finiteness of the fibers and the field of definition.

The fixed fields of $\Phi^j(M)$ for $0\le j\le\ell(M)$ form a tower from $\mathbb A(v)$ to $\mathbb A(C)$. Each step of degree $2^e$ has elementary abelian group and is generated by $e$ square roots. Indeed take a basis of the dual group and the quadratic subfields fixed by the kernels of those characters. Their compositum is the whole step because the kernels intersect trivially. Along $p(v)$ all functions are real meromorphic germs. Each chosen nonzero square root has constant sign on a sufficiently small positive interval, so it can be computed by a nonnegative root and a fixed sign. All denominators used are nonzero there after shrinking the interval. Roots in one step are parallel. The depth is at most $\ell(M)$ and the joint count at most $\log_2|M|$ with the identity output.

\lead{Separation of branch points.} For a scalar parent $X$, its children are the points $p$ satisfying $\pi(p)=cX^2$, with new scalar $G(p)$. Use the points themselves to label paths. Choose a disk $U$ of radius $\rho$ around zero so small that $G^{-1}(U)$ is a disjoint union of disks $\Delta_i$ about the zeros of $G$, each mapped biholomorphically onto $U$. This follows from the simple zeros and compactness. Shrink $U$ so that $\pi$ is unramified and injective on neighborhoods of their closures, with pairwise disjoint closed images avoiding $V$ and infinity. Only the image belonging to $p_0$ meets zero. Choose
\[
c\rho^2>\max\left\{\max_{w\in V}|w|,\ \max_i\max_{p\in\overline{\Delta_i}}|\pi(p)|\right\}.
\]
Define $\Sigma_0=\{X:cX^2\in V\}$ and
\[
\Sigma_{j+1}=\{X:\text{some }p\in C(\mathbb C)
\text{ satisfies }\pi(p)=cX^2,\ G(p)\in\Sigma_j\}.
\]
Inductively each set lies in $U\setminus\{0\}$. In fact every predecessor of a nonzero scalar in $U$ lies there, since $p_0$ is the only point in the disks above zero. Each scalar has at most one child with scalar in $U$ by disjointness and injectivity of the $\pi$-images. A scalar in $\Sigma_0$ has none. Thus the levels are disjoint, and from a point of $\Sigma_n$ the path reaching $\Sigma_0$ is unique. Along it each transition has nonzero derivative $2cX\,dG/d\pi$ at the corresponding child. Each branch value is represented at every depth by successively taking predecessors in the disk at $p_0$.

\lead{Full path groups.} Above a point of $\Sigma_n$ the paths through level $n$ are locally unramified. Otherwise a parent at some level $j<n$ would have scalar in $\Sigma_0$, placing the starting point in $\Sigma_j\cap\Sigma_n$, contrary to disjointness. A pole of $G$ causes no exception, since $X\mapsto cX^2$ extends across infinity and $\pi$ is unramified there. These assertions follow inductively by lifting each local map to the unramified sheets of $\pi$. Distinct sheets remain distinguished as points even when their scalar values happen to coincide at a specialization.

At the next level precisely one parent meets a branch value, with local degree one in the base parameter. A loop gives the corresponding inertia permutation supported on its children alone. As in \hyperlink{thm:5.2}{Proposition~5.2}, transport to reference fibers puts all local actions in $M$. The branch loops generate the geometric monodromy of $\pi$ because the punctured sphere has fundamental group generated by such loops. Assuming transitivity through level $n$, conjugation therefore supplies at any chosen parent a set of supported elements whose images generate $M/\Phi(M)$, and hence generate $M$. This proves the full bottom kernel and transitivity by induction from the root. With $d=|M|$, the geometric groups are
\[
W_0=1,\qquad W_{n+1}=W_n^d\rtimes M
\]
in the regular action at each vertex.

Primitivity of $G$ ensures that each generic path of points can be recovered from its scalar path, since the base value of each point is known from its parent. All these base values are nonconstant by finiteness of both maps. Thus transitivity gives geometric degree $d^n$ for the scalar path. Each step has degree at most $d$ over the preceding arithmetic field, so $[K_n:K_0]=d^n$ and $r=0$. The normal closure after extension to $\mathbb C(x)$ is the field of all paths. By the constant-field argument of \hyperlink{thm:5.2}{Proposition~5.2}, $W_n$ has index at most two in $\Gamma_n$.

\lead{Regular wreath products.} Let $H$ be a finite 2-group and $W=H^d\rtimes M$ with $M$ acting by left translation on itself. We show
\[
\exp W=\exp H\cdot\exp M,\qquad \ell(W)=\ell(H)+\ell(M).
\]
The extension inequalities give both upper bounds. A finite 2-group has an element of order its exponent. An element of order $\exp M$ has a cycle of that length in the regular action. Placing an element of order $\exp H$ at a single point of that cycle and using the identity elsewhere gives the exponent equality as in \hyperlink{thm:5.2}{Proposition~5.2}.

Write $l=\ell(M)$ and choose $h_j\in\Phi^j(M)\setminus\Phi^{j+1}(M)$ for $0\le j<l$. Start with a class in $H/\Phi(H)$ supported at the identity coordinate of the base modulo $\Phi(H)^d$. Successively take commutators with the canonical lifts of $h_0,\ldots,h_{l-1}$ as in \hyperlink{thm:5.2}{Proposition~5.2}. The result comes from $\Phi^l(W)\subseteq H^d$. In the base quotient the original class is added once at each coordinate
\[
h_{l-1}^{\epsilon_{l-1}}\cdots h_1^{\epsilon_1}h_0^{\epsilon_0},
\qquad \epsilon_j\in\{0,1\}.
\]
These coordinates are distinct. Reduction modulo $\Phi(M)$ determines $\epsilon_0$, and cancellation on the right followed by reduction modulo $\Phi^2(M)$ determines $\epsilon_1$, and so on. In particular the identity coordinate receives the original class exactly once. Letting the original class vary, we see that the projection of $\Phi^l(W)$ to the identity coordinate generates $H$ modulo $\Phi(H)$ and equals $H$. Since $W$ maps onto $M$, its length is at least $l$, and $\ell(W)=l+\ell(\Phi^l(W))\ge l+\ell(H)$.

Iteration gives $\exp W_n=(\exp M)^n$ and $\ell(W_n)=n\ell(M)$. The bounded index has no effect on either rate. \hyperlink{thm:3.1}{Theorem~3.1} and \hyperlink{thm:3.2}{Proposition~3.2} now give the matching lower bounds.\proofend

\result{Corollary 6.2.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:6.2}{}} Even with $\lambda_2=2$, the value of $\mu_2$ is unbounded among one-coordinate real square-root systems. In particular $\mu_2/\lambda_2$ is unbounded.

\lead{Proof.} Razmyslov \cite{Razmyslov} proved that the variety of groups of exponent dividing four is not solvable. By local finiteness for exponent four (Sanov, recalled in \cite{Razmyslov}), finite groups in this variety have unbounded derived length. Indeed any fixed derived-word identity failing in the variety already fails in the finite subgroup generated by the witnesses. Such groups are 2-groups and those of derived length greater than one have exponent exactly four. Since each Frattini factor is abelian, derived length is at most Frattini length. Apply \hyperlink{thm:6.1}{Theorem~6.1}.\proofend

\Needspace{11\baselineskip}
\section{A fractional rate and the cost of grouping steps}\label{sec:7}

\result{Proposition 7.1.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:7.1}{}} Let
\[
T(x)=\frac{-x}{1+2x+\sqrt{1+4x+2x^2}}.
\]
For every integer $k\ge1$, the germ $T^{\circ k}$ has ordinary degree $2^k$ and rates $\lambda_2=\mu_2=k/2$. Its minimum update depth is $\lceil k/2\rceil$ and its minimum joint count is $k$. One coordinate with identity output attains both minima.

\lead{Proof.} The map is analytic near zero with $T(x)=-x/2+O(x^2)$. Any sufficiently small nonzero real algebraic starting point gives a nonvanishing algebraic orbit converging to zero. Direct substitution shows that $T$ is the inverse branch fixing zero of
\[
\Lambda(X)=\frac{-2X}{1+4X+2X^2}.
\]
For the original germ $X_j=\Lambda(X_{j+1})$, so $K_n=\mathbb A(X_n)$. Each extension has degree two by the degree of the rational function $\Lambda$. In particular $r=0$ works.

\lead{Even levels.} The second iterate $\Lambda^{\circ2}$ is a Lattès map in the sense of \cite{Milnor}. In fact
\[
\Lambda^{\circ2}(X)=\frac{4X(1+4X+2X^2)}{(1-2X^2)^2}.
\]
On the elliptic curve $E:y^2=z^3+4z^2+2z$, let $\pi=1/z$, the quotient by inversion. The tangent formula gives
\[
z([2]P)=\frac{(z(P)^2-2)^2}{4z(P)(z(P)^2+4z(P)+2)},
\]
so $\pi\circ[2]=\Lambda^{\circ2}\circ\pi$. Thus only ordinary duplication is needed to compute the rates.

Fix $m\ge1$ and put $N=2^m$. The cover $\pi\circ[N]$ over $\mathbb C$ has degree $2N^2$ and is Galois. Indeed translations by $E[N]\cong(\mathbb Z/N\mathbb Z)^2$ and inversion give that many distinct automorphisms, with the torsion description following from complex uniformization. Its intermediate cover $\Lambda^{\circ 2m}$ corresponds to the subgroup generated by inversion. Hence the geometric normal-closure group is the image of $E[N]\rtimes\{\pm1\}$ acting on the cosets of that subgroup. Each coset has a unique translation representative, so the translation subgroup acts regularly. This remains true for $N=2$, when inversion acts trivially on the cosets. This image contains a copy of $E[N]$ and every element outside it has order two. Its exponent is therefore $N$ and its Frattini length is $m$, since its subgroup generated by squares is $2E[N]$ and further iterations double this subgroup successively.

The arithmetic group $\Gamma_{2m}$ differs by index at most two as in \hyperlink{thm:5.2}{Proposition~5.2}. Thus both numerators of \hyperlink{thm:3.2}{Proposition~3.2} lie between $m$ and $m+1$. Since both limits exist, the even subsequence proves $\lambda_2=\mu_2=1/2$.

\lead{A parallel formula.} Put
\[
a_\pm(x)=\sqrt{1+(2\pm\sqrt2)x},\qquad
Y(x)=\frac{x}{(1+a_+(x))(1+a_-(x))}.
\]
Here $\sqrt2$ is an allowed algebraic constant. To verify the formula let $\Delta=(1+a_+)(1+a_-)$ and $\varrho=a_+a_-$. Then $\varrho^2=1+4x+2x^2$ and
\[
\Delta^2-2(1+\varrho)\Delta+2x^2=0,
\]
by squaring $\Delta-1-\varrho=a_++a_-$. Consequently
\[
1-2Y^2=\frac{2(a_++a_-)}{\Delta},
\qquad 1+4Y+2Y^2=\frac{(a_++a_-)^2}{\Delta}.
\]
Substitution gives $\Lambda^{\circ2}(Y(x))=x$. Since $Y(0)=0$ and $(\Lambda^{\circ2})'(0)=4$, uniqueness of the local inverse proves $Y=T^{\circ2}$. The two roots are evaluated in one layer.

For $T^{\circ k}$ the observation field at level $n$ is $\mathbb A(X_{kn})=K_{kn}$, because the last value recovers every preceding value by iterating $\Lambda$. The successive degrees are $2^k$ from the start. \hyperlink{thm:3.3}{Proposition~3.3} gives both rates. \hyperlink{thm:3.1}{Theorem~3.1} and \hyperlink{thm:3.2}{Proposition~3.2} give the stated lower bounds by integrality. Use $\lfloor k/2\rfloor$ successive evaluations of $Y$ and one final evaluation of $T$ if $k$ is odd. This uses exactly $k$ gates in $\lceil k/2\rceil$ layers.\proofend

Thus the optimal depth per original step drops from one to one half when two steps are grouped. For odd $k$, the rate $k/2$ is not integral, so the ceiling in the depth bound is necessary even for this quadratic inverse branch.

\Needspace{11\baselineskip}
\section{The cost of requiring real square roots}\label{sec:8}

We first measure the depth of a single algebraic function using the action of complex conjugation. We then compare this depth with the cost of a recurrent realization. The comparison allows arbitrary finite state dimension and arbitrary fixed output depth.

\Needspace{8\baselineskip}
\subsection{A filtration that retains conjugation}\label{sec:8.1}

Let $Q$ be a finite 2-group and $\gamma\in Q$ have order dividing two. For every subgroup $H$ containing $\gamma$, put
\[
\Psi_\gamma(H)=\Phi(H)\langle\gamma\rangle.
\]
This is the smallest normal subgroup of $H$ containing $\gamma$ with elementary abelian quotient, as is seen in $H/\Phi(H)$. The operation preserves inclusions and commutes with surjections carrying the distinguished element to the distinguished element. Its iterates reach $\langle\gamma\rangle$, since a proper subgroup of a finite 2-group lies in a maximal subgroup of index two.

\result{Lemma 8.1.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:8.1}{}} Let $B$ be an ordered field with real closure $B^{\mathrm{rc}}$, and let $L/B$ be a finite Galois 2-extension in $B^{\mathrm{rc}}(i)$ with group $Q$. Write $\gamma$ for the restriction of conjugation. For $y\in L\cap B^{\mathrm{rc}}$, the minimum square-root depth over $B$ is
\[
\min\{j\ge0:\Psi_\gamma^j(Q)\text{ fixes }y\}.
\]

\lead{Proof.} The minimum is finite because the iterates reach $\langle\gamma\rangle$, which fixes $y$. Let $B=B_0\subseteq\cdots\subseteq B_j$ be the real fields generated by the successive layers of a calculation. Each $B_{a+1}/B_a$ is an elementary abelian 2-extension. Identify $I_a=\operatorname{Gal}(LB_a/B_a)$ with its restriction subgroup in $Q$. The intersection $LB_a\cap B_{a+1}$ is elementary abelian over $B_a$, and the subgroup of $I_a$ fixing it is exactly $I_{a+1}$ by restriction from the compositum. This subgroup contains $\gamma$ because $B_{a+1}$ is real. Thus $\Psi_\gamma(I_a)\subseteq I_{a+1}$, whence $\Psi_\gamma^j(Q)\subseteq I_j$. If $y\in B_j$, this proves necessity, even when intermediate roots lie outside $L$.

Conversely the fixed fields of the successive iterates of $\Psi_\gamma$ are real and each step is elementary abelian. As in \hyperlink{thm:3.5}{Theorem~3.5}, each step is generated by one parallel layer of real square roots. Signs of the generators can be chosen in the ordered field. This proves sufficiency.\proofend

\Needspace{8\baselineskip}
\subsection{Scalar calculations and finite states}\label{sec:8.2}

Assume the hypothesis of \hyperlink{thm:3.5}{Theorem~3.5}. Call a side of $\alpha$ recurrent if it contains infinitely many terms of the orbit. After discarding a finite prefix, only recurrent sides occur. The germ maps each recurrent side into a recurrent side sufficiently near $\alpha$. Let $\rho_m$ be the maximum over recurrent sides of the least depth of a formula computing $X_m$ from $x$ on that side. Formulas may differ between sides.

On each side use the ordering of $K_0$ by eventual sign, and realize $L_m^\circ=\operatorname{Nor}_{K_0}(K_m)$ by the germs of \hyperlink{thm:3.5}{Theorem~3.5}. Its group is $\Pi_m$ as defined in \hyperlink{thm:3.5}{Theorem~3.5}. \hyperlink{thm:8.1}{Lemma~8.1} applies in this model. Indeed the real algebraic germs in the splitting field form an ordered algebraic extension of $K_0$ and embed in a real closure. Adjoining $i$ if necessary identifies conjugation with ordinary complex conjugation, by taking real and imaginary parts. The fixed-field calculations of the lemma give actual formulas on a sufficiently small one-sided interval by the fixed-sign argument of \hyperlink{thm:3.5}{Theorem~3.5}. Thus the depth for that side is exactly the first index at which $\Psi_\gamma^j(\Pi_m)$ fixes $X_m$.

\result{Theorem 8.2.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:8.2}{}} Under the hypothesis of \hyperlink{thm:3.5}{Theorem~3.5},
\[
\nu(T):=\lim_{m\to\infty}\frac{\rho_m}{m}
=\lim_{k\to\infty}\frac{q_k}{k},
\qquad
\lceil k\nu(T)\rceil\le q_k\le\rho_k.
\]

\lead{Proof.} Composition on the appropriate sides gives $\rho_{m+n}\le\rho_m+\rho_n$, proving existence of the first limit. The side bit of \hyperlink{thm:3.5}{Theorem~3.5} gives $q_k\le\rho_k$. If only one side recurs, use its formula alone.

Fix $k$ and a realization of the unshifted sample of update depth $q_k$. For each recurrent side choose a residue $e$ modulo $k$ with infinitely many observations on that side. Replace the output by $T^{\circ e}\circ h$ as in \hyperlink{thm:3.5}{Theorem~3.5}, and restrict the initial times in the ordered subsequence construction \cite[Lemma 2.1]{KatoRadicals} to those observations. More explicitly, use starting observations $x_{kj+e}$ on that side and the corresponding states for $x_{kj}$. Include the sequences of all fixed future observations and intermediate gate values. There are countably many polynomials over $\mathbb A$ in these sequences. Successive restriction to infinite subsets and diagonal selection make the sign of each polynomial eventually constant. Modulo eventual equality, the resulting ring has no zero divisors and its fraction field is ordered. Evaluation embeds the observation fields with their one-sided order, since a nonzero analytic germ has no zeros sufficiently close to $\alpha$ off the center. In this field $X_{kn}$ is computed from the current state by $n$ updates and one output of some fixed depth $b_e$.

Let $B$ be generated over $K_0$ by this state, choose a transcendence basis $z$ of $B/K_0$, and put $\kappa=[B:K_0(z)]$. Use the same ordered subsequence for all $n$. For each $m=kn$, embed $L_m^\circ$ into $B^{\mathrm{rc}}(i)$, where $i^2=-1$, extending the given real observation branch. This is possible because the ordered copy of $K_m$ is the one obtained by evaluating its germs on that side. Uniqueness of real closures over an ordered field identifies the two real closures of $K_m$ inside the respective models, and adjoining a square root of $-1$ extends the identification to their algebraic closures. Thus the distinguished conjugation agrees under this identification.

The restriction group $Q=\operatorname{Gal}(BL_m^\circ/B)$ in $\Pi_m$ contains $\gamma$ and has index at most $\kappa$. Indeed adjoining $z$ preserves the group $\Pi_m$ by algebraic independence, and the subsequent base extension to $B$ has degree $\kappa$. A chain from $\Pi_m$ down to $Q$ with successive indices two has length $\log_2[\Pi_m:Q]$. Such a chain is obtained by repeatedly choosing a maximal subgroup containing $Q$. Every term contains $\gamma$, so $\Psi_\gamma^{\lfloor\log_2\kappa\rfloor}(\Pi_m)\subseteq Q$. Applying \hyperlink{thm:8.1}{Lemma~8.1} over $B$ and using monotonicity now shows that
\[
\Psi_\gamma^{nq_k+b_e+\lfloor\log_2\kappa\rfloor}(\Pi_{kn})
\quad\text{fixes }X_{kn}.
\]
Taking the maximum over the at most two sides gives $\rho_{kn}\le nq_k+C_k$ with $C_k$ independent of $n$. Dividing by $n$ proves $k\nu(T)\le q_k$. The upper bound $q_k\le\rho_k$ then proves the limit identity.\proofend

\lead{Example (a bounded saving from state).} In Section~4, for every $k\ge1$,
\[
q_k=0,\qquad \rho_k=s,\qquad \nu(T)=0.
\]
Indeed the stored parameter has rational update $t\mapsto t^{2^k}$ and the output depth is unrestricted. Direct evaluation from $x$ uses
\[
t=2(1-x^{2^s}),\qquad X_k=\bigl(1-t^{2^k}/2\bigr)^{1/2^s},
\]
so $\rho_k\le s$. If fewer layers sufficed on the recurrent side, \hyperlink{thm:4.2}{Lemma~4.2} over $\overline{\mathbb Q}(x)$ would give $X_k^{2^{s-1}}\in\overline{\mathbb Q}(x)$. Its square $1-t^{2^k}/2$ has simple zeros as a function of $x$. Indeed its zeros in $t$ are simple and none equals $2$ for $k\ge1$, whereas $dt/dx$ vanishes only at $x=0$, where $t=2$. A rational square cannot have a simple zero. Thus the saving $\rho_k-q_k=s$ persists for every block length but vanishes after division by $k$.

\Needspace{8\baselineskip}
\subsection{A sharp example}\label{sec:8.3}

\result{Theorem 8.3.}\raisebox{\baselineskip}[0pt][0pt]{\hypertarget{thm:8.3}{}} For all sufficiently large positive integers $c$, set
\[
v=\frac{cx^2}{1-cx^2},\qquad A=\sqrt{1+v^2},\qquad
T(x)=\frac{v}{1+A+\sqrt{2+2A}}.
\]
For a sufficiently small positive algebraic starting value,
\[
d=4,\qquad \lambda_2(T)=\mu_2(T)=1,\qquad
\rho_k=q_k=2k\quad(k\ge1).
\]
Consequently the factor two in \hyperlink{thm:3.5}{Theorem~3.5} is optimal, and the minimum update depth can exceed $\lceil\mu_2(T)\rceil$ even for a scalar formula.

\lead{Proof.} The expansion $T(x)=cx^2/4+O(x^4)$ gives a positive algebraic orbit decreasing to zero. The formula uses two successive roots, so $\rho_k\le2k$.

\lead{The one-step cover.} Write $w=cx^2$ and
\[
f(t)=\frac{4t(1+t^2)}{t^4+4t^3-2t^2+4t+1}.
\]
Over $\mathbb C(w)$ take $u_\pm^2=1\pm i v$ with $v=w/(1-w)$ and choose the branches near $1$ at $w=0$. Their square classes are independent because each has a simple zero where the other is a unit. Put $a=(u_++u_-)/2$ and $b=(u_+-u_-)/(2i)$. Then $a^2-b^2=1$, $2ab=v$, and $t=b/(a+1)$ gives
\[
a=\frac{1+t^2}{1-t^2},\qquad b=\frac{2t}{1-t^2},
\qquad w=f(t).
\]
Since $2a=\sqrt{2+2A}$ and $2a^2=1+A$ on the chosen branch, $t=T(x)$. Thus $f(T(x))=cx^2$. Both $u_\pm$ are rational in $t$ over $\mathbb C$, so the cover is regular with group $M=C_2\times C_2$ generated by the sign changes $\epsilon_+,\epsilon_-$ of $u_+,u_-$. Its branch set is $V=\{1,(1+i)/2,(1-i)/2\}$ by the simple zeros and common simple pole of the two radicands. The two nonreal values give the two individual sign changes.

\lead{Iteration.} Here $f(0)=0$, $f'(0)=4$, and $f(\infty)=0$. Choose a disk $U$ of radius $\delta$ about zero on whose closure $f$ is holomorphic and injective with image disjoint from $V$. Require $c\delta^2$ to exceed both $\max_{\overline U}|f|$ and $\max_{w\in V}|w|$. As in \hyperlink{thm:5.2}{Proposition~5.2}, the starting points $\{X:cX^2\in V\}$ and all their successive predecessors under $cX^2=f(Y)$ lie in $U\setminus\{0\}$. Every path reaching this starting set stays in $U$ up to that time. Such a path is unique from its initial point, has nonzero transition derivatives and cannot return to the set, so the predecessor levels are disjoint. Since $f(0)=f(\infty)=0$, either $0$ or $\infty$ as a child would require its parent to be $0$. Thus paths starting at nonzero predecessor points never reach either value.

At a point of predecessor level $n$, exactly one terminal path meets a branch value at the next step, with local degree one in the base parameter. Loops thus supply each individual sign change supported at a single parent. The fiber transport and transitivity induction of \hyperlink{thm:5.2}{Proposition~5.2} give the full geometric groups $W_0=1$, $W_n=W_{n-1}^4\rtimes M$. Each path has degree $4^n$ over both constant fields by transitivity and the degree bound from its equations. Thus $r=0$ and $\Pi_n=\Gamma_n$. The regular wreath calculation of \hyperlink{thm:6.1}{Theorem~6.1} gives $\exp W_n=2^n$ and $\ell(W_n)=n$. The index of $W_n$ in $\Pi_n$ is at most two by the constant-field comparison in \hyperlink{thm:5.2}{Proposition~5.2}. Hence $\lambda_2=\mu_2=1$.

\lead{Conjugation on the tree.} Use germs for $x>0$ near zero. The distinguished conjugation $\gamma_n$ fixes the chosen path and exchanges the two sign changes at the root, since $u_+$ and $u_-$ are conjugate there. Thus its root permutation fixes the identity child and exchanges $\epsilon_+$ and $\epsilon_-$ in the regular labeling by $M$. It is outside $W_n$, whose root action is by translations. Hence $\Pi_n=\langle W_n,\gamma_n\rangle$. On the subtree of the identity child it acts as $\gamma_{n-1}$, via substitution of the positive germ $T(x)$ for the variable. This substitution commutes with conjugation and identifies the field of all paths in that subtree with a copy of the preceding path field. In particular the stabilizer of this child acts on its subtree through $\Pi_{n-1}$.

\lead{Two layers per level.} Write $\Psi_n=\Psi_{\gamma_n}$ and let $j_n$ be the first $j$ for which $\Psi_n^j(\Pi_n)$ fixes the scalar $X_n$. At level one the arithmetic group is dihedral of order eight. Its squares generate $\langle \epsilon_+\epsilon_-\rangle$, so $\Psi_1(\Pi_1)=\langle \epsilon_+\epsilon_-,\gamma_1\rangle$ moves $X_1$, while $\Psi_1^2(\Pi_1)=\langle\gamma_1\rangle$. Thus $j_1=2$.

For $n\ge2$, let $\widetilde{\epsilon}_+$ lift $\epsilon_+$ in $W_n$ and use the commutator $[y,z]=yzy^{-1}z^{-1}$. The element $\vartheta=[\widetilde{\epsilon}_+,\gamma_n]\in\Phi(\Pi_n)$ acts at the root as translation by $\epsilon_+\epsilon_-$. Put any $h\in W_{n-1}$ in the identity subtree alone, obtaining $h_0$. Then $g=[h_0,\widetilde{\epsilon}_+]\in\Phi(\Pi_n)$ is supported on the identity and $\epsilon_+$ subtrees and has component $h$ at the identity. The element $\vartheta$ carries these two subtrees to the complementary pair. Consequently
\[
[g,\vartheta]\in\Phi(\Psi_n(\Pi_n))\subseteq\Psi_n^2(\Pi_n)
\]
fixes the first level and still has component $h$ in the identity subtree.

Let $J$ be the stabilizer of the identity child in $\Psi_n^2(\Pi_n)$. It contains $\gamma_n$ and maps onto $\Pi_{n-1}$ by the preceding commutators and the action of conjugation. Thus $\Psi_n^j(J)$ maps onto $\Psi_{n-1}^j(\Pi_{n-1})$ and is contained in $\Psi_n^{j+2}(\Pi_n)$. For $j=j_{n-1}-1$ some element of this image moves the terminal scalar in the chosen subtree. Hence $j_n\ge j_{n-1}+2$. \hyperlink{thm:8.1}{Lemma~8.1} and the explicit formula give $2n\le j_n=\rho_n\le2n$. \hyperlink{thm:8.2}{Theorem~8.2} now yields $q_k=2k$ for every $k$.\proofend

\Needspace{11\baselineskip}
\section{Questions}\label{sec:9}

Can the readability hypothesis in \hyperlink{thm:4.1}{Theorem~4.1} be removed? More generally, which subfields must be rationally observable in a minimal-depth realization?

For initial costs one can minimize over nonnormal ordered extensions admitting a recurrent update. Comparing that minimum with \hyperlink{thm:2.1}{Theorem~2.1} requires both a real embedding and compatibility with the shift.

For scalar square-root formulas, Theorems~\hyperlink{thm:3.5}{3.5} and~\hyperlink{thm:8.2}{8.2} give
\[
\mu_2(T)\le\nu(T)\le2\mu_2(T),\qquad
\lceil k\nu(T)\rceil\le q_k\le\rho_k.
\]
\hyperlink{thm:7.1}{Proposition~7.1} attains the lower endpoint for $\nu(T)$ and \hyperlink{thm:8.3}{Theorem~8.3} attains the upper endpoint. Both examples satisfy $q_k=\lceil k\nu(T)\rceil$. The example after \hyperlink{thm:8.2}{Theorem~8.2} also satisfies this equality, even though $q_k<\rho_k$ for every $k$. Is $q_1=\lceil\nu(T)\rceil$ always true under the scalar formula hypothesis?

For general finite-dimensional real square-root realizations without a scalar formula, \hyperlink{thm:3.4}{Corollary~3.4} gives
\[
\mu_2(T)\le\inf_{k\ge1}\frac{q_k}{k}
=\liminf_{k\to\infty}\frac{q_k}{k}
\le\limsup_{k\to\infty}\frac{q_k}{k}
\le\lim_{k\to\infty}\frac{\widehat q_k}{k}.
\]
Does $q_k/k$ always converge? Can accommodating all starting residues increase the asymptotic rate?

\Needspace{9\baselineskip}
\section*{AI disclosure}
\phantomsection\addcontentsline{toc}{section}{AI disclosure}

ChatGPT (GPT-6.3 Astra), including the use of Codex, contributed to the initial mathematical arguments and drafting, including the normal extension cost, layered calculations and genus obstruction.

Claude Opus 5.6 provided AI review of successive drafts and literature suggestions. It proposed the Frattini-length bound, exponent subadditivity, the starting-window comparison, the sampling law, convergence for the maximum over residues and the scalar factor-two bound via complex square roots. It supplied the primitive-element argument, the two-coordinate example and parameter bounds for \hyperlink{thm:5.1}{Proposition~5.1}.

Claude Opus 5.6 also proposed the degree-eight correspondence and wreath product argument, the general finite 2-group construction with separation on a curve and the application of Razmyslov's theorem. It suggested the fractional-rate example and the grouped-step question. For Section~8 it proposed the degree-four example, the conjugation filtration, the comparison with auxiliary state, the subtree commutators and the scalar asymptotic identity. It also identified the bounded depth saving in the example from Section~4.

ChatGPT (GPT-6.3 Astra), including the use of Codex, checked the proposed arguments and references and revised the manuscript. It extended the limit argument to Sylow 2-subgroups, aligned observation windows, supplied the residue selection and lower-limit arguments, and developed the real subfield proof of \hyperlink{thm:3.5}{Theorem~3.5} with its improved finite-step bound and two-sided update.

For Sections~5--7, ChatGPT (GPT-6.3 Astra) derived the binary-tree character proof and the unbounded-gap corollary, detailed the rational path argument, used the split-fiber theorem over large fields, verified its citation and supplied the Riemann--Roch incidence argument. It derived the even-level duplication proof and parallel two-step formula and checked the identities symbolically. For Section~8 it developed the fixed-field converse, the comparison on recurrent sides and the proof of sharpness, and checked the algebraic identities, the bounded saving argument and the low-level permutation actions with conjugation on every level.

ChatGPT (GPT-6.3 Astra), including the use of Codex, prepared and checked the LaTeX source and PDF.
\phantomsection\end{document}